\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{microtype,amsmath,amssymb,amsthm,booktabs,array,graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Parity-dependent exact collective cycles of Langton ants on regular triangular tessellations}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\bset}[1]{\{#1\}}
\newcommand{\word}[1]{\ensuremath{\mathtt{#1}}}
\newcommand{\fwd}{\mathcal F}
\newcommand{\rev}{\mathcal R}
\title{Parity-dependent exact collective cycles of Langton ants on regular triangular tessellations}
\author{T. daesaka}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study identical two-state Langton ants sharing an initially homogeneous
board on the regular triangular tessellation $\{3,q\}$, with $q=6$ in the
Euclidean plane and $q>6$ in the hyperbolic plane. Place $q$ ants in the
triangles surrounding one vertex, with rotationally related incoming
edges. We prove that the labeled joint state, including the entire board,
returns to its initial value with least period
$P(q)=q^2-2q+4$ for even $q$ and $P(q)=2q^2-10$ for odd $q$.
The numbers of distinct read cells and maximum black cells are respectively
$q(q-2)^2/2$ and $q(q^2/2-3q+6)$ in the even case, and
$q(q^2-4q+2)$ and $q(q^2-4q+1)$ in the odd case.
The proof constructs oriented annuli and decomposes the trajectory into
reversible fan scans and a finite bridge. The odd case requires a further
annulus because two neighboring fans share an already flipped triangle.
The ants never read the same cell in one round, yet each reads cells
modified by another ant; the cycle is a connected collective motion, not
a union of disjoint pairs. The same trajectory holds under simultaneous
updates and any fixed sequential order without exclusion.
Exact computations corroborate the analytic proof.
\end{abstract}

\section{Introduction}
Langton's ant is a deterministic walker whose turn is controlled by a
two-state environment that it modifies at every step \cite{langton}.
The possibility of organizing complicated trajectories into finite
blocks motivates the study of exact recurrent motions rather than merely
finite-time trajectory statistics. Generalizations to regular graphs and
symbolic color sequences provide a broader setting for single-ant dynamics
\cite{gajardo,gajardo03}.

Multiple ants sharing a board have been studied since the early work of
Beuret and Tomassini \cite{beuret}. Fatès and Chevrier \cite{fates}
and Belgacem and Fatès \cite{belgacem} demonstrated collective cycles,
gliders and the role of update schemes on square grids. In particular,
the latter reported an empirical period law for a family of even-sized
linear configurations. More closely related, McGinnis and Webb
\cite{mcginnis} constructed arbitrarily large periodic two-particle
trajectories in a triangular \emph{site} lattice with scattering turns
of magnitude $2\pi/3$. They identified periodic dynamics of the entire
system with an odd number of particles as an open question in their
model. The distinction between that lattice and the present one matters:
our ants occupy triangular \emph{faces}, so their adjacency graph is
the degree-three dual $\{q,3\}$, not the degree-six triangular site
lattice. At $q=6$ it is the honeycomb graph, on which single-particle
scattering dynamics in homogeneous and random environments have been
studied by Webb and Cohen \cite{webb}. We neither claim priority for
collective periodicity itself nor resolve the odd-particle question in
the degree-six model.

Our contribution is an explicitly specified family of collision-free,
interacting $q$-ant initial conditions on the infinite regular tilings
$\{3,q\}$, and closed, proven formulas for its least joint period,
footprint and peak number of black cells for \emph{every} $q\ge6$.
The formulas differ at leading order between even and odd $q$.
The proof identifies the geometric source of this parity dependence.
To our knowledge, the particular family and its formulas are not
reported in the preceding literature.

\section{Model and statement}
Write $\{3,q\}$ for a tessellation by regular triangles, $q$ meeting at
each vertex. Fix an orientation of the ambient surface. A state consists
of a color $c(X)\in\{0,1\}$ for each triangle $X$ and a labeled list
of ant poses $X[e]$, where $e\in\Z/3\Z$ denotes the reference edge of
$X$. The reference edge is the edge through which the ant last entered.
Locally number the vertices of each triangle counterclockwise, with edge
$e$ joining vertices $e$ and $e+1$. An ant reads $b=c(X)$, flips $c(X)$,
and crosses edge
\[
  e' = e + 2b-1\pmod 3.
\]
Its reference edge in the adjacent triangle becomes the common edge.
This defines the white and black turn conventions without reference to a
global coordinate frame. On a regular triangular tessellation these are
opposite turns of magnitude $\pi/3$ relative to the incoming direction.
Reflecting the entire construction and exchanging the two turn directions
gives the mirror version.

A round moves each ant once. In simultaneous updates the old colors are
used for all reads, and a cell occupied by one ant is flipped once. In
case of multiple occupancy one may flip either once or with the parity
of occupancy; the distinction will not arise. A sequential round applies
the same single-ant rule once to each labeled ant, in a fixed order,
without stopping or exclusion on arrival.

Choose a central vertex $v$, let its consecutive neighbors be
$w_i$, $i\in\Z/q\Z$, and orient the central triangles as
\[
 C_i=(v,w_i,w_{i+1}).
\]
Initially all cells have color zero, and ant $i$ has pose $C_i[0]$.
Thus the first move is from $C_i$ into $C_{i+1}$.
A period means exact return of \emph{all} labeled poses and the complete
color configuration. Let $V$ count distinct cells read by at least one
ant in a period, and $M$ be the maximum number of black cells at a
round boundary. Define layers by the nested annuli in Section~\ref{sec:annuli}.

\begin{theorem}\label{thm:main}
For every integer $q\ge6$ the specified initial state is periodic, with
least period $P$, footprint $V$, peak $M$, and greatest read layer $L$
as follows:
\[
\begin{array}{c|cc}
 &q\text{ even}&q\text{ odd}\\ \hline
 P&q^2-2q+4&2q^2-10\\
 V&q(q-2)^2/2&q(q^2-4q+2)\\
 M&q(q^2/2-3q+6)&q(q^2-4q+1)\\
 L&3&4
\end{array}
\]
Within one period the board is entirely white at positive times $2$
and $P$ only. The result holds for all the update schemes just described.
\end{theorem}

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{figure.pdf}
\caption{(a) Schematic initial fan. Each triangular face contains one ant;
arrows show the first displacement, and the highlighted radial edge is
the reference edge of ant 0. The drawing is combinatorial, not a hyperbolic
metric embedding. (b) Black orbit counts at round boundaries for two
neighboring degrees, computed from the words proved below.}
\label{fig:start}
\end{figure}

\begin{lemma}[Rotational reduction]\label{lem:rot}
Let $a$ be the rotation about $v$ taking $C_i$ to $C_{i+1}$. At every
round boundary the board is invariant under $a$ and the pose of ant $i$
is $a^i$ applied to the pose of ant 0. Every triangle orbit has $q$
elements, so no two ants read the same cell in any round.
\end{lemma}
\begin{proof}
The finite rotation group acts freely on cell centers: the only fixed
point of a nonidentity rotation is $v$, not a triangle center.
The initial state has the asserted symmetry. The turning and edge-crossing
rule is equivariant under orientation-preserving isometries. Each ant
therefore reads the same color and changes a distinct cell, and the
symmetry is retained at the next boundary. Induction proves the claim.
In a sequential round each ant reads its own original cell, which has
not been modified by another ant that round. Arrival alone makes no
change to the board. Thus the same induction applies to every sequential
order, and the two simultaneous conventions also coincide.
\end{proof}

By Lemma~\ref{lem:rot}, we may track one representative pose and the set
of black rotational orbits. Each read of zero increases the orbit count
by one; each read of one decreases it by one. It is essential, however,
to retain the representative's sector index, rather than only its
rotational orbit: the latter could give a spurious shorter return.
The agents are genuinely coupled. In round 1 ant $i+1$ flips
$C_{i+1}$. In round 2 ant $i$ reads that cell as black. These influences
form a directed cycle through all $q$ labels and recur every joint period.
Hence the collective cycle cannot be partitioned into spatially
noninteracting pairs or independent smaller groups.

\section{Oriented annuli and scan lemma}
\label{sec:annuli}
We construct the infinite tiling combinatorially to establish the
non-overlap required for the color proof. The central fan is layer 1.
Assume an oriented disk whose boundary vertices have cyclic predecessor
$U^-$ and successor $U^+$, and whose boundary vertex $U$ is incident
to $h(U)$ triangles of the disk. Initially $h(w_i)=2$.
Attach a new vertex $S(U)$ outside each boundary edge $(U,U^+)$,
and put
\[
 \begin{split}
 K(U)&=q-h(U)-2,\\
 Z(U,0)&=S(U^-),\quad Z(U,K(U))=S(U),\\
 E(U)&=(U^+,U,S(U)),\\
 F(U,j)&=(U,Z(U,j-1),Z(U,j)),\quad 1\le j\le K(U).
 \end{split}
\]
The interior vertices $Z(U,j)$ of each new boundary chain are new and
distinct. The new boundary is obtained by concatenating
$Z(U,1),\ldots,Z(U,K(U)-1),S(U)$ in cyclic order. Its vertices have
$h(Z)=2$ and $h(S)=3$. The old boundary vertices now have degree $q$.
Since $q\ge6$, all chains have $K(U)\ge1$, and the addition forms
an annulus without identifications other than the specified edges.

For completeness, this abstract construction is the intended regular
tiling, not a finite approximation with extra hidden identifications.
The nested disks have union a simply connected surface, with two faces
at every edge and $q$ faces at every vertex. Give each triangle the
regular Euclidean metric for $q=6$, or the regular curvature $-1$
hyperbolic metric with angles $2\pi/q$ for $q>6$, and glue by edge
isometries. The angle sum is $2\pi$, so the resulting intrinsic
metric is locally the corresponding constant-curvature metric also at
the vertices. It is complete: the union of the closed triangles incident
to the vertices of any fixed closed triangle is finite, compact and
contains that triangle in its interior. The distance from the triangle
to the exterior of this neighborhood has a positive lower bound
uniform over triangles for fixed $q$, since their finite local stars have
only finitely many combinatorial types and identical constituent
metrics. A Cauchy sequence eventually stays within one such compact
neighborhood. The complete simply connected constant-curvature surface
is the Euclidean or hyperbolic plane. Its triangulation is precisely
the regular $\{3,q\}$ tiling (neighboring congruent regular triangles
are determined by the shared edge).
In particular different newly constructed faces remain distinct.
All layer and boundary indices in the proof refer to this construction.

\subsection{Adjacency and fan scans}
The edge-crossing map $\operatorname{Adj}(X,e)$ returns the pose in
the neighboring triangle with reference edge the shared edge.
Central triangles obey
\[
\operatorname{Adj}(C_i,0)=C_{i-1}[2],\quad
\operatorname{Adj}(C_i,1)=E(w_i)[0],\quad
\operatorname{Adj}(C_i,2)=C_{i+1}[0].
\]
For a boundary vertex $U$ put $I(U)$ equal to the pose on the inner
side of edge $(U,U^+)$. The entire remaining rule is Table~\ref{tab:adj},
obtained by matching the endpoints of the ordered edges:
\begin{table}[ht]
\centering\small
\begin{tabular}{llll}
\toprule
Face & Edge 0 & Edge 1 & Edge 2\\\midrule
$E(U)$ & $I(U)$ & $F(U,K)[2]$ & $F(U^+,1)[0]$\\
$F(U,j)$ & $F(U,j-1)[2]$ if $j>1$ & $E(Z(U,j-1))[0]$ &
$F(U,j+1)[0]$ if $j<K$\\
& $E(U^-)[2]$ if $j=1$ && $E(U)[1]$ if $j=K$\\
\bottomrule
\end{tabular}
\caption{Adjacency, with $K=K(U)$. The endpoint convention for $Z$
applies. The inner poses are $I(w_i)=C_i[1]$,
$I(Z(T,j))=F(T,j+1)[1]$, and $I(S(T))=F(T^+,1)[1]$.}
\label{tab:adj}
\end{table}

\begin{lemma}[Fan scans]\label{lem:fan}
For a boundary vertex $U$, the following ordered pose lists are legal
if every cell in them is initially white or black, respectively:
\[
\begin{aligned}
 \fwd(U)&=(E(U^-)[0],F(U,1)[0],\ldots,F(U,K)[0],E(U)[1]),\\
 \rev(U)&=(E(U)[0],F(U,K)[2],\ldots,F(U,1)[2],E(U^-)[2]).
\end{aligned}
\]
The forward list ends at pose $I(U)$, and the reverse list at
$I(U^-)$. They read exactly the same $K+2$ cells in opposite order.
Shortening the forward list by its last entry and the reverse list
by its first entry gives scans of the same smaller cell set.
Two distinct full exterior fans in a single annulus share a face if and only
if their old boundary vertices are adjacent, in which case they
share exactly the edge triangle between these vertices.
\end{lemma}
\begin{proof}
For a white read at pose $X[e]$ use column $e-1$ of Table~\ref{tab:adj};
for a black read use column $e+1$. The displayed lists and endpoints
follow successively from these columns. The short lists inherit their
internal transitions. Every $F(U,j)$ has exactly one old boundary
vertex $U$; every $E(U)$ has exactly the two old neighboring vertices
$U,U^+$. All other vertices are new. This gives the asserted overlaps.
\end{proof}

\section{Even degrees}
Write $k=q-4=2m$, $m\ge1$, and abbreviate
$E_i=E(w_i)$, $F_i(j)=F(w_i,j)$.
For odd $j=1,3,\ldots,k-1$, let $D_{i,j}$ be the full fan at
$Z(w_i,j)$ in layer 3. Its size is $k+2$. Across the entire boundary
these chosen vertices are nonadjacent: successive odd indices are
separated by an even index, and successive sectors are separated by
$S(w_i)$. By Lemma~\ref{lem:fan}, all the chosen fans are pairwise
disjoint, including their rotational copies. Write $D_j$ for their
sets of rotational orbits, $D=\bigcup_{j\text{ odd}}D_j$. A symbol
$C,E,F_j$ without sector denotes one rotational orbit; these and
the $D_j$ are pairwise disjoint. In lists, $+D_{i,j}$ denotes its
white forward scan and $-D_{i,j}$ its black reverse scan.
Put
\[
 A=\word{11}\word{0}^{k+2},\qquad B=\word{00}\word{1}^{k+2}.
\]
Here and below exponents denote concatenated repetitions. A list
$F_i(a{:}b)[e]$ means the sequence for consecutive indices from $a$
to $b$ (increasing or decreasing as required).

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}cll@{}}
\toprule
Stage & Ordered read poses & Read word\\\midrule
I &$C_0[0],C_1[0]$ & $\word{01}$\\
II &$E_1[0],F_2(1{:}k)[0]$ & $\word{0}^{k+1}$\\
III &$\begin{aligned}
 &(E_2[1]\text{ if }j=1;\ F_3(j-1)[1]\text{ otherwise}),\\
 &F_3(j)[0],+D_{3,j}\quad(j=1,3,\ldots,k-1)
 \end{aligned}$ & $A^m$\\
IV &$\begin{aligned}
 &F_3(k)[1], E_3[1], C_3[1], C_2[2], C_1[2],\\
 &E_1[0],F_1(k)[2]
 \end{aligned}$ & $\word{1001010}$\\
V &$-D_{1,k-1}$ & $\word{1}^{k+2}$\\
&$F_1(j+2)[1],F_1(j+1)[2],-D_{1,j}$ & $B^{m-1}$\\
&$\qquad(j=k-3,k-5,\ldots,1)$ &\\
VI &$F_1(1)[1], E_0[2], F_0(k{:}1)[2], E_{-1}[2], C_{-1}[1]$ & $B$\\
\bottomrule
\end{tabular}
\caption{Even-degree itinerary. Each read is made before the move.
The final step arrives at $C_0[0]$. Empty index ranges are omitted.}
\label{tab:even}
\end{table}

\paragraph{Geometric itinerary.}
Table~\ref{tab:even} follows by Table~\ref{tab:adj} and
Lemma~\ref{lem:fan}. Specifically, I exits at $E_1[0]$ and II at
$E_2[1]$. In III the two black reads cross edges 2 and 1:
the first enters $F_3(j)[0]$, the second enters the forward fan at
$Z(w_3,j)$, and the scan exits at $F_3(j+1)[1]$. The last such exit
is $F_3(k)[1]$. IV is the listed seven-step bridge through the central
fan, and ends at $E(Z(w_1,k-1))[0]$. A reverse scan in V exits at
$F_1(j)[1]$; the next two white reads enter the reverse scan for $j-2$
when this remains positive. VI crosses the inner fan in reverse
and ends at $C_0[0]$. Thus all sector labels, not just their orbits,
are restored.

\paragraph{Color legality.}
The first two reads of the central orbit flip it twice, leaving the
board white. Stage II blackens precisely $E,F_1,\ldots,F_k$.
Each repetition in III clears two of those orbit colors and fills
a previously unused $D_j$: first $E,F_1$, then $F_2,F_3$, and so on.
It leaves $D\cup\bset{F_k}$ black. Stage IV flips in sequence
$F_k,E,C,C,C,E,F_k$ with exactly the listed colors, leaving
$D\cup\bset{C,F_k}$. The first reverse scan in V clears $D_{k-1}$;
each subsequent pair of white reads restores two $F$ colors, then
erases the next disjoint black $D_j$. V ends with
$\bset{C,F_2,\ldots,F_k}$. Stage VI adds $F_1,E$ and clears
$F_k,\ldots,F_1,E,C$. The result is an empty black set.
These disjointness and color checks are an induction on the number
of fan scans, so the listed word is realized for every even $q$.

\paragraph{Counts and minimality.}
The word is
\begin{equation}\label{eq:evenword}
 W_e=\word{01}\word{0}^{k+1} A^m\word{1001010}
       \word{1}^{k+2}B^m .
\end{equation}
Its length is $2+(k+1)+2m(k+4)+7+(k+2)=k^2+6k+12
=q^2-2q+4$. The number of distinct orbit cells is
$k+2+m(k+2)=(k+2)^2/2$. At the end of III the black-orbit count is
$|D|+1=m(k+2)+1$. IV attains $|D|+2$. Stage II and III cannot
exceed this; the bridge IV has count increments
$-1,+1,+1,-1,+1,-1,+1$, and the reverse stage V first erases
$k+2$ colors and then alternates increments $+2,-(k+2)$.
VI has the same increments and reaches zero. Consequently the peak
is $m(k+2)+2=q^2/2-3q+6$.
The count after II is $k+1\ge3$, and before each full forward
scan the two black reads leave a positive count. In IV the count
is at least $|D|>0$. After the first reverse scan in V at least
$C,F_k$ remain black; all later reverse scans also leave a positive
count until the final read of VI. Thus the only intermediate zero
is at $t=2$, when the representative is at $E_1[0]$, not $C_0[0]$.
This establishes least joint period. Multiplication by $q$ gives
$V,M$ in Theorem~\ref{thm:main}; the path reads layer 3 and no higher.

\section{Odd degrees}
Now $k=q-4=2n+1$, $n\ge1$. The final odd-index forward scan used
in the even case is no longer available at an interior chain vertex:
the last outer edge instead meets a shared vertex. The following
families express the resulting extra annulus. Retain $E_i,F_i$ and
define
\[
\begin{aligned}
 u_i&=Z(w_i,1),&G_i(j)&=F(u_i,j),\\
 A_i&=E(S(w_{i-1})),&R_i&=E(u_i),&
 J_i&=F(Z(w_i,2),1).
\end{aligned}
\]
The symbols $A_i$ (faces) and $A$ (a color word) are distinct.
\begin{itemize}\setlength\itemsep{1pt}
\item $D_{i,j}$: full layer-3 fan at $Z(w_i,j)$ for
$j=1,3,\ldots,k-2$. It has $k+2$ cells;
$D_{i,1}=\bset{A_i,G_i(1),\ldots,G_i(k),R_i}$.
\item $L_i$: shortened layer-3 fan at $S(w_i)$, omitting $E(S(w_i))$.
Since $K(S(w_i))=k-1$, it has $k$ cells.
\item $H_{i,j}$: full layer-4 fan at $Z(u_i,j)$ for
$j=1,3,\ldots,k-2$, of size $k+2$.
\item $Q_i$: full layer-4 fan at $S(u_i)$, of size $k+1$.
\end{itemize}
Let $D_j,L,H_j,Q$ stand for the corresponding orbit sets, and
$D=\bigcup_j D_j$, $H=\bigcup_j H_j$.
Individual faces without sector index also denote orbits.

\subsection{Disjointness}
The layer-3 $D$ vertices have odd chain indices separated by at least
one unselected vertex (also across sectors). The vertex $S(w_i)$
is adjacent to $Z(w_{i+1},1)$, so their full fans would share the
single face $E(S(w_i))=A_{i+1}$. The other neighbor $Z(w_i,k-1)$
has even index and is not selected. Removal of the shared face makes
each $L_i$ disjoint from all $D$ fans; the $L_i$ are also mutually
disjoint. The internal face $J_i$ of the fan at the unselected
$Z(w_i,2)$ belongs to none of these sets.
At layer 4 the selected vertices $Z(u_i,j)$ and $S(u_i)$ are
nonadjacent: the last selected $j=k-2$ is separated from $S(u_i)$
by $Z(u_i,k-1)$, and chains based at different $u_i$ are separated
by unselected boundary vertices. Hence all $H$ and $Q$ fans are
mutually disjoint. Different layers are disjoint by construction.
These statements remain true across all rotational copies, so every
stated size is also the orbit count of one sector's fan.
In particular $D_1,L,H,Q,$ and $\bset{J}$ are disjoint, and the
only potential full-fan overlap specified above has been removed.
This single omitted face is the entrance to the extra layer.

\subsection{Itinerary}
For $D,L,H,Q$, use $+$ and $-$ for forward-white and reverse-black
scans, shortened only for $L$. Table~\ref{tab:odd} gives the complete
itinerary; the eleven bridge rows are expanded in Table~\ref{tab:bridge}.
The word blocks $A,B$ are as defined in the even case.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}cll@{}}
\toprule
Stage & Ordered read poses & Read word\\\midrule
I &$C_0[0],C_1[0]$&$\word{01}$\\
II &$E_1[0],F_2(1{:}k)[0]$&$\word{0}^{k+1}$\\
III &$\begin{aligned}
 &(E_2[1]\text{ if } j=1;\ F_3(j-1)[1]\text{ otherwise}),\\
 &F_3(j)[0],+D_{3,j}\quad(j=1,3,\ldots,k-2)
 \end{aligned}$&$A^n$\\
IV &$F_3(k-1)[1],F_3(k)[0],+L_3$&$\word{11}\word{0}^{k}$\\
V-a &$\begin{aligned}
 &(A_4[1]\text{ if }j=1;\ G_4(j-1)[1]\text{ otherwise}),\\
 &G_4(j)[0],+H_{4,j}\quad(j=1,3,\ldots,k-2)
 \end{aligned}$&$A^n$\\
V-b &$G_4(k-1)[1],G_4(k)[0],+Q_4,J_4[1]$&$A$\\
VI &See Table~\ref{tab:bridge}&$W_c$\\
VII &$G_2(j+2)[1],G_2(j+1)[2],-H_{2,j}$&$B^n$\\
&$\qquad(j=k-2,k-4,\ldots,1)$&\\
VIII &$G_2(1)[1],A_2[2],-L_1$&$\word{00}\word{1}^k$\\
IX-a &$F_1(j+2)[1],F_1(j+1)[2],-D_{1,j}$&$B^n$\\
&$\qquad(j=k-2,k-4,\ldots,1)$&\\
IX-b &$F_1(1)[1],E_0[2],F_0(k{:}1)[2],E_{-1}[2],C_{-1}[1]$&$B$\\
\bottomrule
\end{tabular}
\caption{Odd-degree itinerary. The final pose is $C_0[0]$.
The central bridge word $W_c$ is given in \eqref{eq:oddword}.}
\label{tab:odd}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}clll@{}}
\toprule
& Ordered read poses & Word & Next pose\\\midrule
VI.1 &$R_4[2]$&$\word{1}$&$F_4(2)[1]$\\
VI.2 &$F_4(2)[1],F_4(1)[2],+D_{4,1}$&$\word{0}^{k+4}$&$F_4(2)[1]$\\
VI.3 &$F_4(2)[1]$&$\word{1}$&$F_4(3)[0]$\\
VI.4 &$F_4(3{:}k)[0],E_4[1],C_4[1]$&$\word{0}^k$&$C_3[2]$\\
VI.5 &$C_3[2]$&$\word{1}$&$C_2[2]$\\
VI.6 &$C_2[2]$&$\word{0}$&$E_2[0]$\\
VI.7 &$E_2[0],F_2(k{:}3)[2]$&$\word{1}^{k-1}$&$F_2(2)[2]$\\
VI.8 &$F_2(2)[2]$&$\word{0}$&$R_2[0]$\\
VI.9 &$-D_{2,1},F_2(1)[1],F_2(2)[0]$&$\word{1}^{k+4}$&$R_2[0]$\\
VI.10 &$R_2[0]$&$\word{0}$&$J_2[0]$\\
VI.11 &$J_2[0],-Q_2$&$\word{1}^{k+2}$&$G_2(k)[1]$\\
\bottomrule
\end{tabular}
\caption{Full odd-degree central bridge including sector indices.
The double scan of $D_1$ reconnects the two outer excursions
while restoring the required orbit colors.}
\label{tab:bridge}
\end{table}

\paragraph{Verification of the geometry.}
Stages I and II have the same exits as before. For III and V-a, the
two black steps cross edges 2,1, entering the selected forward fan.
The scan exits at the next even-index $F$ or $G$ pose with reference
edge 1. III therefore exits at $F_3(k-1)[1]$; the next two black
reads reach the shortened fan at $S(w_3)$. Its white scan ends at
$A_4[1]=E(S(w_3))[1]$, the omitted face. The black turn there
initiates the first $H$ scan. V-a exits at $G_4(k-1)[1]$; V-b
enters the full $Q_4$ fan, exits to $J_4[1]$, and reaches $R_4[2]$.

Each bridge transition is a direct application of Table~\ref{tab:adj}
and Lemma~\ref{lem:fan}: VI.1 crosses the inner edge of $R_4$;
VI.2 enters $D_{4,1}$ via $F_4(1)[2]$ and returns to $F_4(2)[1]$;
VI.4--VI.7 traverse the inner fan toward sector 2. VI.9 erases
$D_{2,1}$, exits to $F_2(1)[1]$ and returns to $R_2[0]$.
VI.10 crosses edge 2 into $J_2[0]$, whose black read starts
the reverse $Q_2$ scan. Thus VI.11 exits at $G_2(k)[1]$.
Each pair of white reads in VII and IX-a enters the corresponding
reverse fan, whose black scan exits at $G_2(j)[1]$ or $F_1(j)[1]$,
respectively. Stage VIII crosses into the shortened reverse $L_1$
from $A_2[2]$. After that scan the pose is $F_1(k)[1]$.
IX-b ends at $C_0[0]$. All transitions hold also for $k=3$;
no empty range requires an extra step.

\subsection{Color legality}
The geometrically admissible word must also be consistent with the
actual flipping board. Table~\ref{tab:color} gives checkpoints in
terms of the black orbit set. In III each pair removes two black
orbits and fills a disjoint new fan. IV erases the two remaining
$F$ orbits and fills $L$, not the already-black $A_4$.
In V-a and V-b, the successive pairs of black reads remove
$A,G_1,\ldots,G_k$ of $D_1$, leaving $R$ alone; the white reads
fill the disjoint $H,Q$ and $J$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}cl@{}}
\toprule
After stage & Black orbit set\\\midrule
I & $\varnothing$\\
II & $\bset{E,F_1,\ldots,F_k}$\\
III & $D\cup\bset{F_{k-1},F_k}$\\
IV & $D\cup L$\\
V & $(D\setminus D_1)\cup L\cup\bset{R,J}\cup H\cup Q$\\
VI & $(D\setminus D_1)\cup L\cup\bset{R,C}\cup H$\\
VII & $(D\setminus D_1)\cup L\cup\bset{R,C,G_2,\ldots,G_k}$\\
VIII & $D\cup\bset{C}$\\
IX & $\varnothing$\\
\bottomrule
\end{tabular}
\caption{Odd-degree color checkpoints (sector indices suppressed here
only). All unions displayed are disjoint.}
\label{tab:color}
\end{table}

To verify the central bridge, the orbits $(D\setminus D_1)\cup L\cup H$
stay black and unread throughout VI. In Table~\ref{tab:bridgecolors}
we track the remaining black set $Y$, using
$D_1=\bset{A,G_1,\ldots,G_k,R}$. Each row of the two bridge tables
has matching prescribed colors: every added orbit is initially
absent, every removed orbit present, and the scans involve distinct
members. Thus no hidden revisit within a row changes its legality.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}cl@{}}
\toprule
After substage & Black set $Y$ (excluding fixed black orbits)\\\midrule
Start & $\bset{R,J}\cup Q$\\
1 & $\bset{J}\cup Q$\\
2 & $\bset{J,F_1,F_2}\cup Q\cup D_1$\\
3 & $\bset{J,F_1}\cup Q\cup D_1$\\
4 & $\bset{J,F_1,F_3,\ldots,F_k,E,C}\cup Q\cup D_1$\\
5 & $\bset{J,F_1,F_3,\ldots,F_k,E}\cup Q\cup D_1$\\
6 & $\bset{J,F_1,F_3,\ldots,F_k,E,C}\cup Q\cup D_1$\\
7 & $\bset{J,F_1,C}\cup Q\cup D_1$\\
8 & $\bset{J,F_1,F_2,C}\cup Q\cup D_1$\\
9 & $\bset{J,C}\cup Q$\\
10 & $\bset{J,C,R}\cup Q$\\
11 & $\bset{C,R}$\\
\bottomrule
\end{tabular}
\caption{Detailed bridge color verification. Here $A$ in $D_1$
means the face orbit of $A_i$, rather than a word.}
\label{tab:bridgecolors}
\end{table}

In VII every pair of white reads blackens two unused $G$ orbits and
the associated reverse scan erases a black $H_j$, leaving every
$G_2,\ldots,G_k$ black. VIII blackens $G_1,A$ to restore $D_1$
(its $R$ already black), and erases the shortened $L$.
In IX successive white pairs restore $F$ colors and the reverse
scans clear $D_j$. The final block first blackens $F_1,E$ and then
clears $F_k,\ldots,F_1,E,C$. Induction on the indicated increasing
and decreasing index lists proves all color checkpoints for any $n$.
The final state is all white with representative pose $C_0[0]$.

\subsection{Counts and minimality}
The resulting read word is
\begin{align}
 W_o={}&\word{01}\word{0}^{k+1} A^n\word{11}\word{0}^k A^{n+1}
 W_c B^n\word{00}\word{1}^k B^{n+1},\nonumber\\
 W_c={}&\word{1}\word{0}^{k+4}\word{1}\word{0}^k\word{10}
 \word{1}^{k-1}\word{0}\word{1}^{k+4}\word{0}\word{1}^{k+2}.
 \label{eq:oddword}
\end{align}
The length of $A$ and $B$ is $k+4$ and that of $W_c$ is $5k+15$.
Since $2n+1=k$,
\[
 |W_o|=2+(k+1)+2k(k+4)+2(k+2)+(5k+15)
       =2k^2+16k+22=2q^2-10.
\]
The distinct orbit count, from the disjoint sets $C,E,F,D,L,H,Q,J$,
is
\[
 (k+2)+2n(k+2)+k+(k+1)+1
 =k^2+4k+2=q^2-4q+2.
\]
Each listed orbit is read, and no additional orbit is read. The
highest read layer is 4.

For the black count, at the ends of I through IX its values are
\[
\begin{array}{c|rrrrr}
 &\mathrm{I}&\mathrm{II}&\mathrm{III}&\mathrm{IV}&\mathrm{V}\\\hline
 &0&k+1&k+1+nk&2k-1+nk&k^2+2k-1
\end{array}
\]
\[
\begin{array}{c|rrrr}
 &\mathrm{VI}&\mathrm{VII}&\mathrm{VIII}&\mathrm{IX}\\\hline
 &k^2+k-2&k^2+k-2-nk&k^2-nk&0.
\end{array}
\]
In VI, write $L_0=k^2+2k-1$ for its starting count.
The successive eleven increments relative to $L_0$ are
\[
 -1,\ k+3,\ k+2,\ 2k+2,\ 2k+1,\ 2k+2,\ k+3,\ k+4,\ 0,\ 1,\ -k-1 .
\]
Every substage is monotone. Thus the largest count in VI is
$k^2+4k+1$. Each previous forward block decreases by 2 and then
increases by $k+2$ (by $k$ in IV), with positive minimum starting
from II; no earlier peak exceeds $L_0$.
The reverse blocks subsequently increase by 2 then decrease by
$k+2$ (by $k$ in VIII); their peaks do not exceed the VI peak and
their final counts are positive until the last read of IX.
Therefore the only positive all-white round before $P$ is 2,
at pose $E_1[0]$. This proves minimality for labeled poses and
board, and gives $M=q(k^2+4k+1)$. Together with the even case,
this completes the proof of Theorem~\ref{thm:main}.

\section{Exact verification and implications}
The proof above is analytic; it is not an extrapolation from finite
values of $q$. To guard against transcription errors, the supplementary
Python files implement the itinerary and check every proposed color
and pose against a direct integer-tuple adjacency rule. They also
check reverse adjacencies, unwrapped sector return, footprint, peak,
complete word and the all-white times. We executed this check for
$q=6,\ldots,101$ and $150,151,200,201,300,301,500,501$ (104 degrees).
An independent implementation constructs all faces of the relevant
finite annuli with distinct vertex labels, discovers edges by their two
endpoints, and runs all $q$ labeled ants without the rotational
quotient or the prescribed itinerary. For $q=6,\ldots,20$ (15 degrees),
the full simulation confirms the formulas, complete common word,
all-white times, noncollision and equality with reverse-order
sequential updates. No floating-point geometric comparison is used.
The results and hashes of the read words are included in the supplement.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\toprule
$q=N$&$P$&$V$&$M$&$L$\\\midrule
6 &28&48&36&3\\
7 &88&161&154&4\\
8 &52&144&112&3\\
9 &152&423&414&4\\
10&84&320&260&3\\
11&232&869&858&4\\
20&364&3240&2920&3\\
21&872&7539&7518&4\\
100&9804&480200&470600&3\\
101&20392&989699&989598&4\\
500&249004&62001000&61753000&3\\
501&501992&124748499&124747998&4\\
\bottomrule
\end{tabular}
\caption{Selected exact predictions and verified cases. The complete
verification tables are in the supplement; $q=21$ is covered by
the quotient check.}
\label{tab:examples}
\end{table}

The distinction between even and odd $q$ is geometric rather than
an adjustment to a fitted polynomial. When $k$ is even the last
selected interior fan allows the short central bridge and return.
When $k$ is odd the last chain edge leads to a fan at the shared
boundary vertex $S(w_i)$. Its terminal face is already black because
it belongs to the neighboring $D_1$ orbit. This forces a second
family of fan scans, now in the fourth layer. The extra excursion and
its erasure account for the factor of two in the leading term of
the period and footprint. Although the number of black cells grows
to order $q^3$, the occupied and modified region is completely
erased once per period.

This is a theorem about the specified initial configuration, not
a classification of all initial states, all agent counts, or all
turning rules. Curvature and agent count vary together here, because
$N=q$. In particular it does not identify their independent causal
effects. The sphere ($q=3,4,5$), other triangle poses, divisor-sized
groups $N\mid q$, other polygons, collisions, and random initial
conditions are outside the theorem. It does not establish traveling
highways or generic recurrent behavior. A natural next step is to
test whether analogous fan decompositions yield exact collective
cycles for those configurations.

\paragraph{Data and code availability.}
The accompanying reproducibility archive contains the manuscript,
the two exact implementations, the figure-generation script,
verification tables and execution log, and instructions for rerunning
the checks. All verification scripts use the Python standard library
except the optional figure generator.

\paragraph{AI assistance.}
Generative AI was used substantially in exploring candidate formulas,
developing and checking the proofs, implementing verification code,
reviewing related literature, and preparing the manuscript. The present
version has not undergone independent human peer review.

\end{document}